\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Coarse embeddings into superstable spaces and subspaces isomorphic to ell-p}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\WAP}{WAP}
\DeclareMathOperator{\co}{co}
\DeclareMathOperator{\supp}{supp}
\title[Coarse embeddings into superstable spaces]{Coarse embeddings into superstable spaces\\
and subspaces isomorphic to $\ell_p$}
\subjclass[2020]{Primary 46B20. Secondary 43A60}
\keywords{Coarse embedding, superstable Banach space, weakly almost periodic function, stable metric}
\begin{document}
\begin{abstract}
We prove that every infinite-dimensional Banach space which coarsely
embeds into a superstable Banach space contains a closed subspace
isomorphic to $\ell_p$ for some $1\le p<\infty$. This answers a question
of Kalton in the formulation of Braga and Swift. The key observation
is that a weakly almost periodic function for the discrete topology
can be replaced by a continuous weakly almost periodic function
for the norm topology, preserving its values at every point of
norm continuity. Applied to a cutoff of the invariant
pseudometric of Braga and Swift, this gives the separation property
needed to apply Raynaud's theorem.
\end{abstract}
\maketitle

\section{Introduction}

Raynaud proved that an infinite-dimensional Banach space which
uniformly embeds into a superstable Banach space contains an
isomorphic copy of some $\ell_p$ \cite{R}. Kalton asked about coarse
embeddings \cite[Problem~6.6]{K}. Braga and Swift proved that such
an embedding yields a basic sequence with a spreading model
isomorphic to $\ell_p$ \cite[Theorem~1.4]{BS}. Their estimate concerns the limiting behaviour of finite lists of
coefficients. The question is whether a single sequence in the
original space can be equivalent to the unit vector basis of some
$\ell_p$. We answer \cite[Problem~1.3]{BS} as follows.

\begin{theorem}\label{main}
Let $X$ be an infinite-dimensional Banach space over $\R$ or $\C$.
If $X$ coarsely embeds into a superstable Banach space, then $X$
contains a closed linear subspace isomorphic over its scalar field
to $\ell_p$ for some $1\le p<\infty$.
\end{theorem}

The difficulty is at small distances. Braga and Swift associate
to the embedding a translation-invariant stable pseudometric on $X$.
Its large-scale behaviour is controlled by the embedding, but it
need not be continuous in the norm topology. Raynaud's subspace
theorem requires an invariant stable metric uniformly equivalent to
the norm metric.

We take a weakly almost periodic cutoff on the discrete group,
equal to one near zero and vanishing outside a bounded ball.
We recover continuity by taking a common fixed point of weak
limits of small translations. The resulting function and its dilates separate zero
from the complements of all its neighbourhoods. A characterisation
of metrically stable groups then supplies the metric required by
Raynaud's theorem.

There are two uses of translation invariance here. Braga and Swift
translate both arguments of a distance kernel together to obtain
an invariant pseudometric. An invariant average of a single function
would be constant. We instead impose invariance only under weak
limits of translations whose parameters tend to zero.

\section{Local regularisation}

Let $G$ be a metrisable abelian topological group, written additively,
and let $G_{\rm disc}$ denote the same group with the discrete topology.
Write $L_hu(x)=u(x+h)$. A bounded continuous real function on $G$
is \emph{weakly almost periodic} if its translates form a relatively
weakly compact subset of $C_b(G)$ with the supremum norm. We write
$\WAP(G)$ for the space of these functions. For $G_{\rm disc}$ the ambient
space is $\ell_\infty(G)$. Throughout this section the weak topology is the
one induced by the full Banach dual. In particular, on a weakly
compact subset of $\ell_\infty(G)$ it coincides with the topology
of pointwise convergence, since the latter is Hausdorff.

This local regularisation is related to the theory of continuous vectors
for group representations \cite{dLG,Spronk}. In particular,
Spronk \cite[Corollary~3.6]{Spronk} obtains a complemented copy
of $\WAP(G)$ in $\WAP(G_{\rm disc})$ when continuous weakly almost periodic
functions generate the topology of $G$. We need to prove precisely
this separation property. The local convex hull condition below
ensures that the values used for separation survive.

\begin{lemma}\label{local}
For every $u\in\WAP(G_{\rm disc})$ there exists $v\in\WAP(G)$ such that
\[
 v\in\overline{\co}^{\,w}\{L_hu:h\in U\}
 \qquad\text{for every neighbourhood $U$ of zero}.
\]
In particular $v(x)=u(x)$ wherever $u$ is continuous in the original
topology of $G$.
\end{lemma}

\begin{proof}
All weak closures in the proof are taken in $\ell_\infty(G)$.
Put
\[
 C_U=\overline{\co}^{\,w}\{L_hu:h\in U\},\qquad
 C=C_G,\qquad K=\bigcap_{U\ni0}C_U .
\]
The weak closure of the orbit is compact by hypothesis.
Krein's theorem on closed convex hulls therefore makes $C$ weakly
compact. It is translation invariant. The sets $C_U$ are
weakly closed in $C$ and have the finite intersection property.
Thus $K$ is nonempty, weakly compact and convex.

For a sequence $h_n\to0$ and a free ultrafilter $\U$ on $\N$ define
a linear contraction on $\ell_\infty(G)$ by
\[
             (Pw)(x)=\lim_{n\to\U}w(x+h_n).
\]
For $w\in C$ this pointwise limit is the weak ultralimit of
$L_{h_n}w$, since these translates all belong to $C$. In particular
$Pw\in C$. Commutativity of $G$ gives $PL_k=L_kP$ for every $k\in G$.
If $Q$ arises from $(k_m,\V)$, weak continuity of
the bounded linear operator $P$ therefore gives, for $w\in C$,
\[
 PQw=\mathop{\mathrm{w\!-\!lim}}_{m\to\V}P L_{k_m}w
    =\mathop{\mathrm{w\!-\!lim}}_{m\to\V}L_{k_m}Pw=QPw.
\]

Each $P$ maps $K$ into itself. Given $U$, choose a neighbourhood
$V$ of zero with $V+V\subset U$. For $w\in K\subset C_V$ we have
$L_{h_n}w\in C_U$ whenever $h_n\in V$. Passing to the weak
ultralimit proves $Pw\in C_U$.

By the Markov--Kakutani fixed point theorem the restrictions of
these operators to $K$ have a common fixed point $v$. Thus
$\lim_{n\to\U}v(x+h_n)=v(x)$ for every $x$, every null sequence
$(h_n)$ and every free $\U$. Since $G$ is metrisable, this gives
continuity in its original topology.
The translates of $v$ lie in $C\cap C_b(G)$, a weakly compact set
because $C_b(G)$ is a norm-closed subspace and its weak topology is
the induced one. Hence $v\in\WAP(G)$. Finally $v(x)$ belongs to the
closed convex hull of $u(x+U)$ for every $U$, proving the last claim.
\end{proof}

\section{Proof of Theorem~\ref{main}}

Recall that a metric space is \emph{stable} if
\[
 \lim_{n\to\U}\lim_{m\to\V}d(x_n,y_m)
 =\lim_{m\to\V}\lim_{n\to\U}d(x_n,y_m)
\]
for all bounded sequences $(x_n),(y_m)$ and free ultrafilters
$\U,\V$ on $\N$. We use the same definition for pseudometrics.
A Banach space is \emph{superstable} if every Banach space finitely
representable in it is stable. Here finite representability means
that every finite-dimensional subspace admits linear embeddings
into the target with arbitrarily small relative error in the norm.

Let $f:X\to Y$ be a coarse embedding into a superstable Banach space.
Thus, writing
\[
 \omega(t)=\sup_{\norm{x-y}\le t}\norm{f(x)-f(y)},\qquad
 \rho(t)=\inf_{\norm{x-y}\ge t}\norm{f(x)-f(y)},
\]
we have $\omega(t)<\infty$ for every $t>0$ and $\rho(t)\to\infty$
as $t\to\infty$. We may restrict $f$ to a separable closed
infinite-dimensional subspace of $X$ and use the same notation.

\subsection*{A weakly almost periodic cutoff}
By Braga and Swift \cite[Corollary~3.2]{BS} there is a
translation-invariant stable pseudometric $d$ on $X$ such that
\[
           \rho(\norm{x-y})\le d(x,y)\le\omega(\norm{x-y}).
\]
This is the only use of superstability. Choose $R>1$ with
$\rho(R)>\omega(1)$ and a continuous $\chi:[0,\infty)\to[0,1]$
equal to one on $[0,\omega(1)]$ and zero on $[\rho(R),\infty)$.
Put $u(x)=\chi(d(x,0))$. Then $u$ is one on the unit ball
and vanishes for $\norm x\ge R$.

We claim that $u\in\WAP(X_{\rm disc})$. By Grothendieck's
criterion \cite[Theorem~51]{Ro} it suffices to commute the iterated ultralimits of
$u(x_n-y_m)=\chi(d(x_n,y_m))$ for \emph{arbitrary} sequences. If each sequence is norm bounded
on a set belonging to its ultrafilter, we can make both bounded by
modifying them off these sets without changing either limit. They are then $d$-bounded by the
upper control, so stability and continuity of $\chi$ give the claim.

Otherwise, by symmetry we may suppose $\norm{x_n}\to_\U\infty$.
For each $m$ the inner $n$-limit is zero. For the other order,
if $\norm{y_m}\to_\V\infty$, the inner $m$-limit is zero for every
$n$. In the remaining case $\norm{y_m}\le M$ on a set in $\V$ for
some $M$, so the inner $m$-limit is zero whenever $\norm{x_n}>M+R$.
Both iterated limits are again zero.

\subsection*{Recovering the norm topology}
Lemma~\ref{local} gives $v\in\WAP(X)$ with values in $[0,1]$.
Since $u$ is locally constant at zero and outside
$\overline B(0,R)$, we have $v(0)=1$ and
$\supp v\subseteq\overline B(0,R)$.
For every neighbourhood $U$ of zero choose $r>0$ with
$\overline B(0,r)\subset U$. Then $x\mapsto v(Rx/r)$ belongs to
$\WAP(X)$, equals one at zero and has support in $U$. Indeed
precomposition by a dilation is a linear isometry of $C_b(X)$
carrying translation orbits onto translation orbits.

The additive group of $X$ is Polish. By the characterisation
recorded in \cite[Theorem~52, (3)$\Rightarrow$(1)]{Ro},
it admits a compatible translation-invariant stable metric.
This metric is uniformly equivalent to the norm metric, since
translation invariance reduces both uniform continuity assertions
to continuity at zero. Raynaud's theorem
\cite[Th\'eor\`eme~4.1]{R}, also stated in
\cite[Theorem~53]{Ro}, gives a real-linear isomorphic embedding
of $\ell_p(\R)$ into the underlying real space of $X$ for some
$1\le p<\infty$. This proves the theorem over $\R$.

\subsection*{Complex scalars}
Suppose $X$ is complex and let $J:\ell_p(\R)\to X$ be the real
embedding just obtained. Choose $c>0$ with $\norm{Jx}\ge c\norm x$.
For $z=x+iy\in\ell_p(\C)$ with $x,y$ real, put
\[
                 Az=Jx+iJy,\qquad Bz=Jx-iJy .
\]
Both maps are bounded since $\max\{\norm x,\norm y\}\le\norm z$.
The map $A$ is complex linear and $B$ is conjugate linear. Adding and subtracting their values gives
\[
 \norm{Az}+\norm{Bz}\ge 2c\max\{\norm x,\norm y\}\ge c\norm z.
\]
A coordinate tail consists of all sequences vanishing on a fixed
initial segment. If $A$ is bounded below on such a tail, it gives
the desired copy. Otherwise $A$ fails to be bounded below on every
tail. Starting with the whole space and then taking the tail beyond
the preceding support, choose finitely supported unit vectors $u_j$
with $\norm{Au_j}<c\,2^{-j-2}$ for $j\ge1$. This is possible by
density of the finitely supported unit vectors in the unit sphere of
each tail. Thus $\sum_j\norm{Au_j}<c/2$. Their disjoint supports
make them isometrically equivalent to the unit vector basis.
For $z=\sum_j a_j u_j$ we therefore have
\[
        \norm{Az}\le \sup_j|a_j|\sum_j\norm{Au_j}
                       \le (c/2)\norm z .
\]
Hence $B$ is bounded below on their closed span. The map
$(a_j)\mapsto B(\sum_j\overline{a_j}u_j)$ is a complex-linear
isomorphic embedding of $\ell_p(\C)$ into $X$. In either case the
range is closed by completeness.\hfill$\square$

\subsection*{Formalisation}
The accompanying Lean~4 project contains a proof of
Theorem~\ref{main}. The declaration \texttt{Kalton.Manuscript.coarse}
states the result with all hypotheses explicit. The formal proof
constructs the cutoff from the definition of superstability and
derives the subspace directly from this cutoff over the original
scalar field. A proof guide in the project explains the correspondence
with the argument above.


\begin{thebibliography}{9}
\bibitem{BS} B.~M.~Braga and A.~Swift,
\href{https://arxiv.org/abs/1704.04468}{\emph{Coarse embeddings into superstable spaces}},
Israel J. Math. \textbf{232} (2019), 1--39. Numbering follows
arXiv:1704.04468v2.
\bibitem{dLG} K.~de Leeuw and I.~Glicksberg,
\emph{The decomposition of certain group representations},
J. Analyse Math. \textbf{15} (1965), 135--192.
\bibitem{K} N.~J.~Kalton,
\href{https://kaltonmemorial.missouri.edu/assets/docs/qjm2007.pdf}{\emph{Coarse and uniform embeddings into reflexive spaces}},
Q. J. Math. \textbf{58} (2007), 393--414.
\bibitem{R} Y.~Raynaud,
\href{https://doi.org/10.1007/BF02763170}{\emph{Espaces de Banach superstables, distances stables et
hom\'eomorphismes uniformes}}, Israel J. Math. \textbf{44} (1983), 33--52.
\bibitem{Ro} C.~Rosendal,
\href{https://arxiv.org/abs/1610.01070}{\emph{Equivariant geometry of Banach spaces and topological groups}},
Forum Math. Sigma \textbf{5} (2017), e22. Numbering follows
arXiv:1610.01070.
\bibitem{Spronk} N.~Spronk,
\href{https://arxiv.org/abs/1805.09892}{\emph{Weakly almost periodic topologies, idempotents and ideals}},
arXiv:1805.09892.
\end{thebibliography}
\end{document}